\documentclass[11pt]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\title[Integral Hodge and Tate classes on powers]{Integral Hodge and Tate classes on arbitrary powers}
\author{Eren Ercan}
\hypersetup{pdftitle={Integral Hodge and Tate classes on arbitrary powers}}
\email{eren321@gmail.com}
\date{}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}

\begin{document}
\begin{abstract}
We prove the integral Hodge conjecture on every power of a very general binary factorization threefold, including at two. Over the arithmetic generic field the integral Tate cokernel has exponent $5$ on the threefold and $25$ on every higher power. The square has four cyclic summands of order $25$ and twenty of order $5$. The bound $25$ persists over every finite extension. More generally for degree $d$ with $q=d+1$ prime, the exponent at $q$ on the arithmetic generic $r$th power is $q^r$ for $1\le r\le d/2$. In every even degree we determine the full integral lattice of middle endomorphisms and give an integer presentation of the generic Tate cokernel on the square. For any smooth projective $X$ satisfying rational Hodge on all powers, one integer $D$ suffices to make $D^r$ times every integral Hodge class on $X^r$ algebraic. The least rational length of generating tensors still suffices, uniformly on the Hodge-generic locus of a family. The same exponential bound holds for the full Hodge coniveau filtration and, under the generalized Hodge conjecture in bounded length, for integral strong coniveau in every codimension. Over a finite field we give a middle intersection test for integral Tate with perfect pairings and expected ranks on all powers. A largest elementary divisor $\ell^a$ bounds the cokernel exponent on $X^r$ by $\ell^{ar}$. At a fixed prime rational surjectivity alone gives a linear valuation bound even with torsion and nonsemisimple Frobenius. We obtain one integer for all powers and residue extensions of any abelian variety over a finite field, using the rational CM theorem and Milne's theorem.
\end{abstract}
\maketitle
\tableofcontents

\section{Denominators on all powers}
Let $X$ be smooth projective and geometrically connected of dimension $n$. For instance our binary threefold parametrizes ordered pairs of binary quartics up to separate scalars whose product belongs to a prescribed four-dimensional space of octics. On its square one intersection number detects a class of order $25$ (Section~\ref{three}).

A block of length $s$ in $X^r$ is a set of $s$ distinct positions. Generation in length $h$ means spanning by external products on disjoint blocks of lengths at most $h$, with permutation of the positions. The coefficient ring is specified in each assertion. For complex $X$ write $\mathcal H^c(X^r)$ for the integral cohomology classes of degree $2c$ whose complex images have type $(c,c)$.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}XX@{}}
\toprule
Classes & Hypothesis & Conclusion on $X^r$\\\midrule
Hodge & Rational cycles through the generating length & $D^r$ clears every class, uniformly in families \ref{hod}\\
Hodge coniveau & Rational supports through the filtered generating length & $D^r$ gives integral supports in every degree \ref{conc}\\
Tate at $\ell$ & Full middle intersection matrix, cohomology free & $\ell^{ar}$ from the largest elementary divisor \ref{tate}\\
Tate at $\ell$ & Rational surjectivity only, over a finite field & $\ell^{er}$ for a fixed $e$, including torsion \ref{weak}\\
Abelian varieties over finite fields & Rational input of \cite{CM,MilneNew} & One $D$ for all coefficient primes away from the characteristic and all extensions \ref{ab}\\
Binary threefolds & Very general over $\C$, or arithmetic generic & Integral Hodge at all primes. Sharp Tate exponent $25$ for $r\ge2$ \ref{fullthree}\\
Degree $d=2e$ & Arithmetic generic, $q=d+1$ prime & Sharp $q$-primary exponent $q^r$ for $r\le e$ \ref{square}\\
Squares & Every even degree & Integral Johnson basis and full arithmetic cokernel \ref{integralJohnson}, \ref{smith}\\
\bottomrule
\end{tabularx}
\end{center}

\begin{maintheorem}\label{hod}
There is a least positive length $h$ of rational generation of the Hodge classes on the powers of $X/\C$. There is a positive integer $D$ such that $D^r\mathcal H^c(X^r)$ lies in the integral span of products and permutations of integral Hodge classes of lengths at most $h$. If rational Hodge holds through length $h$, we can choose $D$ so that
\[
 D^r \mathcal H^c(X^r)\ \subset\
 \operatorname{im}\bigl(\CH^c(X^r)\longrightarrow H^{2c}(X^r,\Z)\bigr)
 \qquad(r\ge1).
\]
Products of a fixed finite list of short cycles and their permutations suffice. Both assertions hold on mixed products from a fixed finite list, counting all positions. In a smooth projective family over a smooth connected complex quasi-projective base, $h,D$ work uniformly at Hodge-generic points, assuming for the cycle assertion rational surjectivity through length $h$ at very general points.
\end{maintheorem}

If the integral Hodge map fails after localization at infinitely many different primes as the power varies, rational Hodge already fails on a finite power. Inverting $D$ gives integral surjectivity simultaneously on every power. The additional bound on the valuation is linear in the number of factors.

For $j,c\ge0$, let $M^c H^j(X^r,\Z)$ be the inverse image of the largest rational Hodge substructure with all types $(p,q)$ satisfying $p,q\ge c$. A class is supported on a closed algebraic subset if it restricts to zero on its complement. The generalized Hodge conjecture asks for supports of codimension at least $c$ for the corresponding rational classes.

\begin{maintheorem}\label{conc}
The entire Hodge coniveau filtration on powers of $X/\C$ has a finite least rational generating length $h'$, with degrees and coniveau indices adding under products. For a fixed positive integer $D$ and all $r,j,c$,
\[
 D^r M^c H^j(X^r,\Z)\ \subset\
 \sum_{\substack{\sum j_b=j,\ \sum c_b=c\\ |b|\le h'}}
                \ \boxtimes_b M^{c_b}H^{j_b}(X^{|b|},\Z),
\]
where $b$ runs over blocks of a partition of the positions. If the generalized Hodge conjecture holds through length $h'$, one can choose $D$ so the left side is supported in codimension at least $c$. More precisely it has strong coniveau at least $c$. It is generated by pushforwards of integral classes from smooth projective varieties of dimension at most $nr-c$, using products and permutations of a fixed finite list of maps. Both assertions hold for mixed products. The support conclusion applies in particular to CM abelian varieties by \cite[Corollary 8.2]{CM}.
\end{maintheorem}

In degree $2c$ a support of codimension at least $c$ gives an integral cycle class by duality with top homology. Theorem~\ref{hod} uses only the shorter list required for equal type and gives uniformity in families.

For $X$ over $k=\F_q$ put $p=\operatorname{char} k$ and choose $\ell\ne p$. Integral Tate means surjectivity of the cycle map with $\Z_\ell$ coefficients onto the invariants of geometric Frobenius $F$ on $H^{2c}(X_{\bar k}^r,\Z_\ell(c))$. Write $\nu(r,c)$ for the algebraic multiplicity of $1$ after twisting, including generalized eigenvectors. For any other variety use the analogous notation. We call a pairing perfect if it identifies either lattice with the integral dual of the other.

\begin{maintheorem}\label{tate}
Suppose $H^*(X_{\bar k},\Z_\ell)$ is torsion-free. Let $B\ge2$ be the integer determined by the Frobenius polynomials in Section~\ref{length}. Put
\[
 Z=X^B\times\PP^{nB},\qquad s=\nu(Z,nB).
\]
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There are two lists of $s$ integral codimension-$nB$ cycles on $Z$ over $k$ whose intersection matrix has determinant prime to $\ell$.
\item On every power integral Tate holds in every codimension, the fixed lattices have ranks $\nu(r,c)$, and their complementary pairings are perfect.
\end{enumerate}
More generally, for two such lists with nonzero determinant let $\ell^a$ be the largest elementary divisor over $\Z_\ell$. On $X^r$, $r\ge1$, the integral Tate cokernel is killed by
\[
                       \ell^{ra}.
\]
The nonzero determinant implies semisimplicity of Frobenius and rational Tate on all powers at all coefficient primes, including rational crystalline realization in the convention of Section~\ref{ext}.
\end{maintheorem}

The test also works over each finite extension, with a finite list sufficient for all extensions. One can replace the test variety by $X^{2B}$ if a hyperplane class has top degree prime to $\ell$. The perfect-pairing requirement matters. The theorem does not identify failure of a particular determinant with failure of integral surjectivity.

\subsection{Prior work}
The author's work on all-power Tate via Frobenius pairing generation began independently in November 2026, in the binary factorization programme underlying \cite{E}. For a related rational numerical density criterion using a Frobenius relation lattice, see Baker \cite[Theorem 3 in v1; Theorem 7 in v4]{Baker}.
Zarhin \cite[Theorems 1.10--1.11]{Zar} uses bounded relations of Weil numbers for abelian varieties. Pineda Montoya \cite[Theorem 8.1 and Corollary 8.4]{PM} gives uniform rational finite tests for arbitrary products without Frobenius semisimplicity. His Theorem 3.1 covers rational Hodge coniveau. For Dwork quintics \cite[Corollary 6.5]{PMD} gives integral pair tests at three and, under further hypotheses, at two. His Proposition 7.8 gives the determinant bound on an individual lattice, and \cite[\S7]{PMI} treats integral Frobenius graphs for mirror quintics. The regular Frobenius argument for rational generation by pairs is due to Milne \cite[Theorem 5.1]{Milne}. Here we address integral propagation. Large-characteristic polarization confines the prime divisors. Row symmetrization in a bounded number of variables controls the remaining valuations. Over finite fields the trace dual of the Frobenius commutant controls the eigenprojections. The rational reduction in Section~\ref{length} uses only the semisimple case, since the intersection test detects semisimplicity.

\section{Integral tensors for a reductive group}
Let $V$ be a rational representation of a connected reductive group $G/\Q$ and $L$ any full lattice. Put $I_r=L^{\otimes r}\cap (V^{\otimes r})^G$. The same notation allows a finite direct sum of labelled representations. One keeps the word in the labels by projecting to direct summands.

\begin{lemma}\label{polar}
The least rational length of generation of the invariant tensors is finite. After inverting one integer, this length suffices for the $I_r$ in every degree.
\end{lemma}
\begin{proof}
Write $b=\dim V>0$. Over characteristic zero use finite generation on $b$ copies of $V^\vee$ and Weyl polarization. Project onto degree one in each of $r$ copies. Every monomial in positive-degree multihomogeneous generators assigns disjoint sets of positions to its factors. Thus a degree bound gives a length bound. The spans descend by faithful scalar extension.

Pass to a finite splitting field for the group and representation. For the split root datum choose a split reductive group scheme over $\Z$. For $V$ take the direct sum $L_0$ of the integral dual Weyl modules of its highest weights with their multiplicities, as in \cite[Remark 5.2]{DM}. The chosen characteristic-zero isomorphism identifies the lattices over the integers of the splitting field away from finitely many primes. It suffices to prove the result for $L_0$, since taking the intersection with a rational subspace commutes with flat extension by a discrete valuation ring.

There are constants $b_0,D_0$ such that in algebraically closed characteristic $\ell>b_0$ the invariant algebra on any number of copies of $L_0^\vee$ is generated in degrees at most $D_0$. Indeed Derksen and Makam \cite[Theorem 1.10]{DM} reduce the number of copies to $b$. Their Corollaries 8.4 and 8.8 give the uniform degree bound on these $b$ copies, taking $\ell>b^2$ as well so that their Corollary 6.3 applies. Their good-filtration hypothesis is on the dual of the space of points, which here is the chosen $L_0$.

For each $j\le D_0$, the invariant tensors over a residue field are spanned by reductions of integral invariant tensors outside a finite prime set. In fact the equation for invariance is the kernel of the coaction minus the trivial coaction. To see that only finitely many ranks can drop, restrict matrix coefficients to the open big cell of the split group. Its coordinates are Laurent polynomial and polynomial variables, and coefficient comparison gives a finite integer matrix. The cell is dense in every geometric fibre. Exclude primes of rank drop for these finitely many matrices.

Now let $r$ be arbitrary. The reduction of a tensor in $I_r$ is a group-scheme invariant, by the same coefficient comparison. Over the algebraic closure of the residue field take the multilinear component of the uniform generation statement. It is spanned by products of the reductions in lengths at most $D_0$. The span equality descends to the residue field. Since $I_r$ is saturated in the tensor lattice, reduction embeds $I_r/\ell I_r$ in that tensor space. Nakayama's lemma gives integral spanning over $\Z_\ell$. This step uses no uniform estimate on the reduction of the invariants in unbounded degrees.

Finally reduce $D_0$ to the least rational length $h$. In the finitely many lengths at most $D_0$ the quotient by the span from lengths at most $h$ is finite. Invert its prime divisors and substitute these expressions into all products. This proves the lemma.
\end{proof}

\subsection{Denominators at the excluded primes}
To retain information at small primes we use polarization with a multiplier. The argument works for groups for which reduction of invariants is poorly behaved.

\begin{proposition}\label{linear}
Work over $K=\Q$ or $\Q_\ell$ with integer ring $R=\Z$ or $\Z_\ell$, respectively. Let $G$ act linearly on $V$, of dimension $b$. Assume only that
\[
                 K[(V^\vee)^b]^G
\]
is finitely generated. For any rational generating length $h$ write $J_r$ for the span of products and permutations of the integral invariant tensors through length $h$. Some nonzero $A\in R$, independent of $r$, satisfies
\[
                       (r!)^2 A^r I_r\subset J_r .
\]
Over $\Q_\ell$ we can therefore replace the multiplier by $\ell^{er}$ with a fixed $e$. Over $\Q$ for connected reductive $G$ we can replace it by $D^r$ with a fixed positive integer $D$.
\end{proposition}

\begin{proof}
Choose lattice coordinates $x$ on the $b$ copies, and homogeneous generators $f_i(x)$ of positive degree with integral coefficients. Every integral invariant of degree $r$ on these copies can be written in the $f_i$ with denominators dividing $A_0^r$ for some fixed $A_0$. To see this, take a monic Gr\"obner basis over $K$ of the graph ideal
\[
                         (y_i-f_i(x))_i
\]
with lexicographic order eliminating $x$. Give $y_i$ degree $\deg f_i$. The basis is homogeneous for these degrees. On its finite list of terms the leading comparisons are realized strictly by positive integer weights, using sufficiently separated powers of a large integer. If $w$ is the largest weight of an $x$ variable, a reduction path from an $x$-monomial of degree $r$ has at most $wr$ steps, since the weight decreases on every descendant. Clearing the basis coefficients by $a$ therefore costs at most $a^{wr}$ even after adding all paths. The normal form uses only $y$, since the invariant belongs to $K[f_i]$ and a pure $y$ polynomial reduces inside $K[y]$. This proves the assertion with $A_0=a^w$.

Take $T\in I_r$, viewed as a multilinear form on $r$ dual vectors. Identify the variables in each row of any tableau with at most $b$ rows. On polarizing back, the result is the unnormalized row sum applied to $T$. In the expression just obtained, project to the prescribed multidegree and take the coefficient using each new vector once. Each factor $f_i$ gives a short integral invariant tensor. Clear the fixed denominators expressing this finite list in lengths at most $h$. There are at most $r$ factors. Hence a common $A^r$ sends every row sum of $T$ into $J_r$, also after arbitrary permutations of $T$.

For a partition $\lambda$ of $r$ with at most $b$ rows, take a Young symmetrizer $y_\lambda$ with row sum on the left. In characteristic zero it acts by zero off the Specht type $\lambda$ and has rank one and trace $H_\lambda$ on the Specht module of that type, where $H_\lambda$ is the product of hook lengths. Indeed $y_\lambda^2=H_\lambda y_\lambda$ and the corresponding left ideal is a single Specht module \cite[Chapter 4]{FH}. Thus
\[
 \sum_{\pi\in S_r}\pi y_\lambda\pi^{-1}=H_\lambda^2 e_\lambda ,
\]
where $e_\lambda$ is the central projector. The scalar follows by taking traces and using $\dim[\lambda]=r!/H_\lambda$. Since $H_\lambda$ divides $r!$ and no other partitions occur on $V^{\otimes r}$, summing with multipliers $(r!/H_\lambda)^2$ proves the inclusion.

At a fixed prime use $v_\ell(r!)\le r/(\ell-1)$. In the global reductive case only the finite set of primes in Lemma~\ref{polar} can occur in $I_r/J_r$. Apply the valuation estimate at those primes alone.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.91cm,y=.88cm]
\foreach \y/\last/\colour/\base in {2/3/Blue/1,1/1/Teal/5,0/0/Rust/7}{
\foreach \x in {0,...,\last}{
\draw[line width=.9pt,draw=\colour,fill=\colour!7] (\x,\y) rectangle ++(1,1);
\node[text=\colour] at (\x+.5,\y+.5) {$\mathbf{\number\numexpr\base+\x\relax}$};}}
\foreach \x/\y in {0/0,1/1,2/2,3/2}{\draw[Ink,densely dashed] (\x+.17,3.28)--(\x+.17,\y-.24);}
\node[anchor=west,text=Blue] at (4.38,2.5) {$v_1,v_2,v_3,v_4\mapsto x_1$};
\node[anchor=west,text=Teal] at (4.38,1.5) {$v_5,v_6\mapsto x_2$};
\node[anchor=west,text=Rust] at (4.38,.5) {$v_7\mapsto x_3$};
\node[anchor=west,align=left] at (9,1.54) {$H_{(4,2,1)}=6\cdot4\cdot2\cdot3$\\[5pt]
$\dim[4,2,1]=35$\\[5pt]$\sum_\pi\pi y\pi^{-1}=144^2 e$};
\draw[thin,Ink!40] (0,-.52)--(14.5,-.52);
\node at (7.2,-1.08) {$[t_1\cdots t_7]\, f\bigl(\sum_{i=1}^4t_iv_i,\ t_5v_5+t_6v_6,\ t_7v_7\bigr)
 =\displaystyle\sum_{\sigma\in S_4\times S_2}\sigma T$};
\end{tikzpicture}
\caption{For $f(x_1,x_2,x_3)=T(x_1,x_1,x_1,x_1,x_2,x_2,x_3)$ the coefficient recovers a row sum without division. Alternating in the dashed columns before identifying rows and summing over conjugates recovers a multiple of the isotypic projection. Only the number of rows needs a bound.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{hod}]
Take $V=\bigoplus_jH^j(X,\Q)$ and the connected Hodge group generated over $\Q$ by the Hodge circle. It is reductive by polarizability, equivalently by semisimplicity of its tensor category. Its invariants in fixed total degree are precisely the equal-type classes. Use the free cohomology lattice, writing $L$ for cohomology modulo torsion. External product identifies $L^{\otimes r}$ with cohomology modulo torsion on $X^r$, and the exponent of torsion on $X$ kills the torsion on every power. Indeed the integral K\"unneth sequences split additively, and both tensor and Tor terms involving torsion are killed by that exponent. The permutation signs do not change a span. Apply Proposition~\ref{linear} and clear the denominators of cycles for bases through length $h$. A common short denominator $d$ costs at most $d^r$, since every block is nonempty. Lift the equality modulo torsion and multiply once by the torsion exponent, absorbing both factors into $D$. Products and permutations of those cycles suffice. Label the cohomology of each variety separately for mixed products.

Here a Hodge-generic point has the minimal dimensions of the Hodge spaces in every tensor degree under consideration. On the universal cover of the base the rational flat tensors of equal type everywhere form the Hodge tensors at a very general point. Indeed each local rational tensor has an analytic Hodge locus, and a countable cover by flat charts suffices. At any point of minimal dimensions these same tensors exhaust the Hodge spaces. Their saturated lattices are transported by every path between such points. This proves uniformity of the first assertion.

For the cycle assertion take the initial point also outside the images of all nondominating components of finite products of the relative Hilbert schemes of the short powers. There are countably many such components and their images are closed by projectivity. Choose simultaneous representatives for all the finite basis expressions, using differences of cycles. A component containing their tuple dominates the base. Every target point admits a tuple on that component, connected to the first by a path there. Flat families of cycles have locally constant cohomology classes under transport, as one sees by restriction to curves and compatibility of cycle class with specialization. At a Hodge-generic target the transported classes give the same integral span. This proves uniformity with the original denominators.
\end{proof}

\section{The full Hodge coniveau filtration}\label{fil}
The integral statement for equal type has a filtered version. We prove it separately because reduction of highest-weight vectors presents a difficulty absent for invariants. In positive characteristic a highest-weight line in an induced module need generate only its socle.

\subsection{Weights and short highest-weight vectors}
Work first modulo torsion, with the graded lattice $L$ in $V$ used in Theorem~\ref{hod}. Intersect the rational coniveau spaces with the tensor lattice. Choose a splitting field for the Hodge group $G$ and choose a maximal torus and positive roots. Write $\mu$ for the dominant representative of the Hodge circle cocharacter, with exponents $p-q$ on type $(p,q)$. Write $\Gamma$ for the finite image of Galois on the based root datum. A constituent with highest weight $\lambda$ in degree $j$ belongs to the rational space of coniveau at least $c$ after scalar extension precisely when
\begin{equation}\label{weight}
             \langle\gamma\lambda,\mu\rangle+2c\le j
                           \qquad(\gamma\in\Gamma).
\end{equation}
Indeed a rational Hodge substructure is $G$-stable. All Galois conjugates of any constituent must occur, and the maximum circle exponent on each is the indicated pairing. Complex conjugation accounts for the opposite exponents. The sum of the permitted isotypic components descends and has the required types \cite[Lemma 3.2]{PM}. In a fixed degree the permitted weights form a lower ideal for dominance. Adding weights adds the corresponding inequalities.

Split the letters of $V$ into irreducibles of specified degrees over the splitting field, preserving this decomposition integrally outside finitely many primes. Use the simply connected cover $S$ of the derived group. In a fixed word the central character is prescribed, so the highest weight for $S$ determines the full label for $G$. We use $\Delta_\lambda,\nabla_\lambda$ for the Weyl and induced modules for $S$. A good filtration has factors $\nabla_\lambda$, and a Weyl filtration has factors $\Delta_\lambda$. We recall the facts used below \cite[II.2, II.4]{Jantzen}, \cite[\S4 and Corollary 6.3]{Mathieu}.
\begin{itemize}
\item Good filtrations can be ordered by any linear extension of dominance, smallest first, grouping equal weights. The Weyl order is reversed. Tensor products preserve both properties.
\item $\operatorname{Hom}_S(\Delta_\lambda,T)$ identifies with the highest vectors of weight $\lambda$ in $T$. For $T=\nabla_\xi$ this space has dimension $\mathbf1_{\lambda=\xi}$ and $\operatorname{Ext}^1_S(\Delta_\lambda,T)=0$. The socle of $\nabla_\xi$ is simple of highest weight $\xi$.
\end{itemize}

\begin{lemma}\label{highest}
In characteristic zero and in every sufficiently large characteristic, over algebraically closed fields, the highest vectors of each weight in an arbitrary word are spanned by products on disjoint blocks of highest vectors of bounded length, with the prescribed sum of weights.
\end{lemma}
\begin{proof}
Add to the list of letters the duals of the fundamental Weyl modules of $S$. The letters and their duals may all be taken simple with both filtrations outside finitely many primes. Indeed for a fixed characteristic-zero highest weight the integral map from the Weyl to the induced module taking highest line to highest line is an isomorphism after inverting its determinant, and its image in each characteristic is simple. Apply the multilinear generation argument of Lemma~\ref{polar} to the enlarged sum for $S$, keeping the letters by projection. This gives a single length bound for invariants, also after reduction at all sufficiently large primes.

Let $W$ be an original word. For a dominant weight $\lambda$ of $S$ take the tensor $F$ of fundamental Weyl modules whose highest weights sum to $\lambda$. Its top weight occurs once. Its Weyl filtration starts with $\Delta_\lambda$, generated by the tensor of highest vectors. Since $W$ has a good filtration, $\operatorname{Ext}^1_S(F/\Delta_\lambda,W)=0$. Consequently
\[
 (W\otimes F^\vee)^S=\operatorname{Hom}_S(F,W)
       \longrightarrow\operatorname{Hom}_S(\Delta_\lambda,W)
\]
is onto. Evaluate a product of short invariants on these fundamental highest vectors. Each nonzero factor gives a highest vector in its original positions. A factor with only auxiliary letters evaluates to zero since the corresponding nonempty sum of fundamental weights is nonzero. For a torus the original individual letters suffice.
\end{proof}

\subsection{From lines to entire induced modules}
There are finitely many types of short highest vectors in Lemma~\ref{highest}, recording their letters, full weight $\lambda_i$ and total degree $j_i$. We can take the same types in every sufficiently large characteristic. Indeed in any fixed finite list of words we can spread the full characteristic-zero decompositions and the corresponding simple modules by inverting finitely many denominators and determinants. Form the monoid of nonnegative integers $(u_i,c)$ satisfying
\[
       \sum_i u_i\big(j_i-\langle\gamma\lambda_i,\mu\rangle\big)
                        \ge 2c\qquad(\gamma\in\Gamma).
\]
By Gordan's lemma it has a finite set of generators. Thus in each product for an allowed weight we can group the factors into blocks of length bounded by a constant $H$ and assign integers $c_b\ge0$ with sum $c$, so each block satisfies \eqref{weight} for its own degree and $c_b$. Exclude the finitely many further primes necessary to spread the decompositions through length $H$, including the lattice intersections for the permitted components. In each grouped block a nonzero product of highest vectors lies in a simple submodule of its permitted space. In an isotypic component this amounts to choosing one line in the multiplicity space.

In characteristic zero the translates of these products span the desired space, proving bounded generation rationally. In positive characteristic let $W$ again denote one word. Give it a good filtration with permitted weights first and all copies of one weight together. The multiplicities $m_\lambda$ agree with characteristic zero by equality of formal characters. For a permitted stage write
\[
 W_{\le\lambda}/W_{<\lambda}=\nabla_\lambda^{\,m_\lambda},
\]
using the chosen total order. The highest vectors of weight $\lambda$ in $W$ project isomorphically onto the highest lines of this stage, by the Hom and Ext formulas above.

Consider one of the products spanning those vectors, and tensor the corresponding simple block submodules inside $W$. Call the resulting module $T$. It has a good filtration with top factor $\nabla_\lambda$ once and all other labels strictly smaller in dominance. Its image lies in $W_{\le\lambda}$, since a nonzero image in a later induced factor would contain its simple socle and hence a weight absent from $T$. By the same reasoning the lower factors of $T$ map to zero in the displayed quotient. The map there therefore factors through $\nabla_\lambda$, and each component is scalar since $\operatorname{End}_S(\nabla_\lambda)$ consists of scalars. In particular its image contains the entire copy in the direction determined by the given highest vector. As those vectors span, the products of the permitted short spaces fill this stage modulo the preceding ones.

It follows that the span of reductions of short products has dimension at least
\[\sum_{\lambda\ {\rm permitted}} m_\lambda\dim\nabla_\lambda.\]
This is the characteristic-zero dimension of the required space. The products already belong to the reduction of the corresponding saturated lattice, so equality holds. Summing over the words, descending and applying Nakayama proves integral generation away from finitely many primes. As in Lemma~\ref{polar} finite indices through length $H$ allow us to use the least rational length $h'$.

\subsection{The remaining denominators and supports}
On $b=\dim V$ copies consider the graded algebra
\[
           \bigoplus_{r,c\ge0} M^c\Sym^r(V^{\oplus b})\,t^c
                    \ \subset\ \Q[x,t].
\]
Here $M^c$ uses \eqref{weight} in each cohomological degree, and the symmetric algebra is ordinary. The algebra is finitely generated by the rational block assertion just proved. In fact the projection to symmetric powers is split equivariantly by averaging in characteristic zero, so the images of short products span. Choose integral generators homogeneous in the copy degrees, cohomological degree and $c$. The graph reduction of Proposition~\ref{linear} applies with $t$ among the eliminated variables. A monomial of length $r$ has $c\le nr$, so its initial weight is at most a constant times $r$. Polarizing the rows preserves the filtration and its indices add on the resulting products. The same Young symmetrizers therefore give the multiplier $(r!)^2A^r$ for products through $h'$. Only finitely many primes have to be retained. The K\"unneth and torsion arguments of Theorem~\ref{hod} give the claimed $D^r$.

Finally, on smooth projective varieties rational coniveau equals rational strong coniveau by Deligne \cite[Theorem 2.1]{BO}. Thus under the support hypothesis choose pushforward expressions from smooth projective sources for bases in the finitely many short degrees, using resolutions of supports. Clear their denominators and the short cohomological torsion. Exterior products of pushforwards are pushforwards from the product sources, so the dimension deficits add. Absorbing the short multipliers into $D$ proves Theorem~\ref{conc}. In particular \cite[Corollary 8.2]{CM} gives this conclusion for arbitrary mixed powers of a fixed finite list of CM abelian varieties.

\section{Rational input and integral cycles over extensions}\label{descent}
\begin{theorem}\label{MT}
Let $X$ be smooth projective over a finitely generated subfield $K$ of $\C$. Suppose rational Hodge holds on all powers and the Mumford--Tate conjecture holds on total cohomology with the Tate line at the primes in a set $\Sigma$. There is one positive integer $D$ such that for every finite extension $K'/K$, every $\ell\in\Sigma$ and every $r\ge1$, the integral Tate cokernel on $X_{K'}^r$ is killed by $D^r$. A finite list of geometric cycles, their products and permutations, followed by traces, suffices. This holds for mixed products under the joint hypotheses.
\end{theorem}
\begin{proof}
Represent the short classes from Theorem~\ref{hod} over a single finite Galois extension $L/K$. Indeed each complex representative lies on a Hilbert component and can be joined there to a point over $\bar K$, preserving its class. Enlarge $D$ to kill cohomological torsion. The connected $\ell$-adic group fixes, in each twisted degree, precisely the rational Hodge tensors after extension to $\Q_\ell$, by the group hypothesis. Every finite extension retains that connected group. Integral comparison and saturation identify the intersection with the free lattice with the $\Z_\ell$-extension of the Betti lattice of these classes. Hence the class times $D^r$ has a representative over $LK'$. Trace down to $K'$. The class is fixed, so the extra factor is $[LK':K']$, a divisor of $[L:K]$. Absorb the latter integer into $D$. For torsion, one additional copy of its exponent suffices, by the K\"unneth argument in Theorem~\ref{hod}.
\end{proof}

There is a fixed-prime result with no semisimplicity or duality requirement over finite fields. Here the rational assertion means surjectivity onto the fixed vectors, irrespective of the order of a pole.

\begin{theorem}\label{weak}
Let $X/\F_q$ be smooth projective and fix $\ell\nmid q$. If rational Tate holds on all powers over $\F_q$ at $\ell$, there is a constant $e$ such that on each $X^r$ the integral cokernel has exponent dividing $\ell^{er}$. If rational Tate holds over all finite extensions, $e$ can be chosen independently of the extension. Cohomological torsion is allowed. The same statements hold for mixed products.
\end{theorem}
\begin{proof}
On total rational cohomology over a finite splitting field of $\Q_\ell$ include the parity operator $(-1)^j$ in degree $j$ and use $q^{-j/2}F$ there, with one choice of square root. Their common invariant tensors in even total degree are precisely the twisted fixed spaces. The group they generate has Zariski closure a diagonalizable group times at most one additive group. Indeed the Jordan parts belong to the closure, and powers of a nontrivial unipotent element are dense in the one-parameter group of its logarithm. Invariant polynomials on $b$ copies are finitely generated. For the additive part this is Weitzenb\"ock's theorem \cite{Wei}. The commuting diagonalizable part acts on the resulting finite type algebra. Choose finitely many weight generators and take the monomials of weight zero, a finitely generated monoid by the integral cone lemma, including the finite congruences. The same reasoning applies over $\Q_\ell$ by descent, or one can run Proposition~\ref{linear} over the splitting integers and descend the inclusions by faithful flatness. Polarization as in Lemma~\ref{polar} gives a finite rational length.

Use the lattice modulo torsion. The natural product map identifies the tensor of the free quotients with the free quotient on the product. Indeed the cohomology complexes over the discrete valuation ring split noncanonically into their cohomology groups in the derived category, and derived K\"unneth gives the assertion on the free summands. A resolution of a cyclic torsion summand $R/\ell^u$ by multiplication by $\ell^u$ shows that its tensor with any other complex is killed in cohomology by $\ell^u$, by a chain homotopy. The torsion exponent on every product therefore divides the initial common exponent. Short rational surjectivity clears the denominators of bases of the free fixed lattices in the bounded lengths. Proposition~\ref{linear} and products give the bound on the free quotient, and one further torsion exponent gives the assertion.

For extensions use the integer $m$ below. In characteristic zero the generalized eigenspaces contributing fixed vectors for $F^d$ after twist are those with eigenvalue of order dividing $d$, and on each the kernel of the unipotent part minus one is unchanged by taking a positive power. Thus on the free quotient the fixed lattice is the same as for $F^{\gcd(d,m)}$. Use the cycles from that subfield and the uniform torsion exponent.
\end{proof}

For finite fields Pineda Montoya's rational test \cite[Theorem 8.1]{PM} suffices for the hypothesis here. The constant in Theorem~\ref{weak} can depend on the integral representation and on the short cycle indices. The middle determinant below gives a numerical bound from a single matrix and controls all coefficient primes at once.

\section{The length for a finite field}\label{length}
Let $\alpha_1,\ldots,\alpha_t$ be the distinct eigenvalues on total cohomology with degrees $j_i$ determined by weights. Keep one copy of each eigenvalue, irrespective of multiplicity. Define
\[
 \mathcal M=\left\{u\in\Z_{\ge0}^t:
     \sum j_i u_i=2c,\quad \prod_i\alpha_i^{u_i}=q^c
          \text{ for some integer }c\right\}.
\]
An atom is a nonzero element not expressible as the sum of two nonzero elements. Take $B$ to be the maximum of two and the largest coordinate sum of an atom. This is computable from the Frobenius polynomials. Here is one construction.

Take their splitting field $K$ and let $m=|\mu(K)|$. Work first with even total degree and replace equality by equality up to a root of unity. The equations then are
\[
   \sum_i(2v(\alpha_i)-j_i v(q))u_i=0\qquad (v\mid p).
\]
Indeed away from $p$ each root is a unit by integrality and duality. At every archimedean place purity gives absolute value one after twisting. Kronecker's theorem proves the assertion. The cone of these equations is rational polyhedral. In the even-degree lattice, take primitive generators on its rays and lattice points of the half-open parallelepipeds in a simplicial subdivision. They generate the potential monoid by subtraction of integer parts. The residual eigenvalue defines a character to $\mu(K)$. A word of product one in this finite group splits into words of product one of length at most $m$, by repetition of partial products. Grouping the finite generators in this fashion gives generators of $\mathcal M$, from which redundant elements may be removed. Over $k_d=\F_{q^d}$ raise the character to $d$ before this last step. Its kernel depends only on $\gcd(d,m)$.

For a uniform elementary estimate put $b=\sum_j\dim H^j$ and $H=\max(1,2n\,b!)$. The normalized slopes $v(\alpha_i)/v(q)$ are in $[0,j_i]$ and have denominators dividing $b!$ by \cite[Lemma 8.2 and \S8.3]{PM}, or the determinant of crystalline Frobenius on each isoclinic part. Each reduced slope denominator divides the dimension of its isoclinic part, which is at most $b$. Thus the matrix after clearing denominators has entries bounded by $H$. A ray on $s$ indices is given by maximal minors of $s-1$ independent rows on those indices. Its primitive integral vector has entries bounded by $b!H^b$ and imposing parity costs at most two. At most $b$ rays are used in each parallelepiped. Since $[K:\Q]\le b!$ and $m\le2(b!)^2$, one may take
\[
                       B\le\max(2,4b^2(b!)^3 H^b).
\]
This bound is intended only for existence. The atom calculation can be much smaller.

\begin{lemma}\label{blocks}
If Frobenius is semisimple, rational fixed tensors are generated in length $B$. If a torsion-free cohomology lattice, after extending to the integers of a splitting field at $\ell$, is the direct sum of its intersections with the eigenspaces, the same assertion holds integrally.
\end{lemma}
\begin{proof}
Choose bases in the eigenspaces. An invariant basis word in a twisted even degree has counts in $\mathcal M$. An atom decomposition partitions the positions, and each subword has its own integral twist by purity. The argument works over the splitting integers in the stated case since a nonzero eigenvalue difference acts injectively there, whether or not a unit. Fixed lattices commute with flat extension as kernels. Faithful descent proves both assertions.
\end{proof}

\section{The middle intersection matrix}
Put $R=\Z_\ell$. For $j$ write $L_j=H^j(X_{\bar k},R)$ and let $C_j=\End_F(L_j)$. In middle degree on $X^2$, Poincar\'e duality identifies the K\"unneth block of degrees $2n-j,j$ after twisting with $\End(L_j)$. Its complementary block pairs with it by trace after transposition, up to sign. The same identification carries fixed points to the commutant.

\begin{lemma}\label{trace}
Suppose $F$ acts semisimply on $L_j\otimes\Q_\ell$. Let $C_j^\#$ be the dual lattice of $C_j$ in the rational commutant for the trace form. If $\ell^a C_j^\#\subset C_j$, then every spectral projector of $F$ on $L_j$ over the integers $\OO$ of a splitting field becomes integral after multiplication by $\ell^a$.
\end{lemma}
\begin{proof}
Write $L_\alpha=(L_j\otimes\OO)\cap V_\alpha$ for the lattice in each eigenspace. The inclusions
\[
 C_j\otimes\OO\ \subset\
 \prod_\alpha\End_\OO(L_\alpha)\ \subset\
 C_j^\#\otimes\OO
\]
follow by restriction and by integrality of the trace of a product. The coordinate identities of the middle order are precisely the projectors. In particular at $a=0$ they split the original extended lattice, even if differences of eigenvalues are nonunits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tate}]
The intersection rank is bounded above by the dimension of the rational fixed space, in turn bounded by $s$. A nonzero determinant forces equality. Thus Frobenius has no nontrivial Jordan block at one in this twisted middle degree. All short spaces of degree $2c$ on $X^u$, $u\le B$, embed there by using the unit on the remaining copies and the class $h^{nB-c}$ on projective space with $h$ the hyperplane. This embedding is split by intersection and pushforward using $h^c$ and zero-cycles of degree one on the extra copies of $X$. Such cycles over a finite field exist since a geometrically connected smooth projective variety has points over all sufficiently large extensions by Lang--Weil. The complementary embedding uses the dual positions, so the pairings agree. If $\deg H^n$ is a unit, the same construction uses powers of $H$ on $B$ extra copies, distributing total degree $nB-c$ among them and dividing by the unit top degrees on retraction.

In particular the conjugation operator on every $\End(L_j\otimes\Q_\ell)$ is semisimple at one. On endomorphisms of a generalized eigenblock conjugation is unipotent, so it must be the identity. The block is scalar, proving semisimplicity on $X$. The argument applies in every rational realization, since the intersection numbers and Frobenius polynomials agree by the Weil conjectures and Katz--Messing \cite{KM}.

Let $T$ be the middle fixed lattice on $Z$ and $T^\#$ its dual for the intersection form. The two cycle lists are full rational bases there. For $v\in T^\#$ pairing with the second list gives integral coordinates in the dual basis, so Smith reduction of the matrix gives
\[
                  \ell^a T^\#\subset \langle\text{first list}\rangle_R
                  \subset T\subset T^\# .
\]
Consequently $\ell^a$ suffices to represent integral fixed classes on every short block by cycles over $k$. Also $\ell^a C_j^\#\subset C_j$: embed a trace-dual element using the endomorphism block on $X^2$ and the padding above. It pairs integrally with every middle fixed class, since the complementary projection is integral, commutes with Frobenius and gives an element of the complementary commutant. Retract after multiplying by $\ell^a$. This proves the hypothesis of Lemma~\ref{trace}.

There is a saving when applying the two bounds together. On any short product let $P$ denote the rational projection to its twisted Frobenius-fixed space along the other eigenvalues. For an arbitrary integral class $v$ in that degree, $\ell^a Pv$ is represented by integral cycles with $R$ coefficients. In fact embed $v$ in the middle test as above. The projection there pairs with every fixed class as the original integral class does, by Frobenius invariance of the twisted pairing. Hence the projection belongs to $T^\#$. Multiply by $\ell^a$ and retract, using that the embedding and retraction commute with the twisted projections. This works also over $\OO$.

Now fix an ordered eigenvalue word of length $r$ having the required product after twist. Partition its positions into $k$ short blocks by the atom decomposition. To project a pure integral tensor to this word, select the eigenvalues on all but one slot in each block. This costs $\ell^{(r-k)a}$ by Lemma~\ref{trace}. In a block with twist $c'$ the last eigenvalue must be $q^{c'}$ divided by the product of the ones already selected. Thus the projection $P$ on that block gives the missing selection, including the entire eigenspace at repeated eigenvalues. The preceding paragraph realizes these $k$ projections by cycles after multiplication by $\ell^{ka}$. Products and permutations give the required projected tensor at total cost $\ell^{ra}$. Decompose an integral fixed class into integral pure tensors before projecting, sum over the fixed words, and descend by faithful flatness. This proves the bound.

If $a=0$, the extended lattice splits. Each fixed eigenword pairs perfectly with the inverse twisted word by integral duality, so the complementary pairings are perfect after descent. Semisimplicity gives the expected ranks. Conversely (ii) and the projective bundle formula give the corresponding statements on $Z$. Lift two dual bases by cycles with $R$ coefficients. Reduction modulo $\ell$ allows their replacement by integer combinations without changing invertibility. If using $X^{2B}$, (ii) applies to it directly.
\end{proof}

\section{Every extension and all coefficient primes}\label{ext}
Here rational crystalline Tate refers to the span over $W(k)[1/p]$ of cycle classes in the fixed space of the \emph{linear} $q$-power Frobenius on the twisted isocrystal. Equivalently one can take the fixed part of the semilinear $p$-power operator over $\Q_p$, by unramified descent on that space. The proof of Theorem~\ref{tate} with rational coefficients uses intersection ranks, the endomorphism block and Lemma~\ref{blocks}, so it applies verbatim in this realization.

\begin{corollary}\label{all}
Use the integer $m$ of Section~\ref{length}.
\begin{enumerate}[label=(\roman*)]
\item Over all finite extensions, condition (ii) of Theorem~\ref{tate} is equivalent to the tests (i) over $k_d$ for $d\mid m$, using the corresponding lengths. For fixed $\ell$ it is enough to take $d=m/\ell^j$ for $0\le j\le v_\ell(m)$.
\item A single nonzero determinant over $k_m$ gives rational Tate and numerical equals homological equivalence on every power over every extension for all coefficient primes. For every $\ell\ne p$ outside the prime divisors of $m$, the determinant and the cohomological torsion of $X$, it gives integral Tate with perfect pairings on every power over every extension.
\end{enumerate}
\end{corollary}
\begin{proof}
The fixed rational spaces for $F^e$ and $F^{\gcd(e,m)}$ after twist agree, by the root-of-unity criterion. The same holds integrally by intersection. Classes over a divisor field pull back to the larger field. To descend from $k_d$ to $k_{d'}$ for $d'\mid d$ of prime-to-$\ell$ index, take the trace of a representing cycle and divide by the index. The averaging operator is a projection self-adjoint for the complementary pairings. Thus perfect pairings descend too. For $d'\mid m$ use $d$ with the same $\ell$-part and full prime-to-$\ell$ part of $m$. Rationally one can always descend from $k_m$. Surjectivity and the perfect rational pairings identify the two equivalence relations. The excluded torsion primes form a finite set by Gabber \cite{Gab}.
\end{proof}

The elementary divisor also controls the torsion primes. If $\ell^u$ kills the cohomological torsion of $X$ and $\ell^a$ is the largest elementary divisor of the matrix over $k_m$, then
\begin{equation}\label{allbound}
                  \ell^{ar+u+v_\ell(m)}
\end{equation}
kills the integral cokernel on $X^r$ over every extension. In fact pass to the free quotients on all geometric cohomologies. Their product decompositions are integral by the proof of Theorem~\ref{weak}, and duality on them is perfect by the universal coefficient sequence over $\Z_\ell$. Apply the entire forward determinant argument of Theorem~\ref{tate} on those lattices. It uses kernels on free quotients, so it even represents fixed classes there that might not lift to fixed classes before multiplication. A class fixed over $k_t$ on the free quotient is fixed over $k_m$. Represent its multiple there, pass to $k_{mt}$ and trace to $k_t$. This costs $m$. The difference upstairs is now torsion and one further $\ell^u$ suffices.

The finite-field result applies to a finite list of geometrically connected varieties by taking $X$ to be their product. To recover an arbitrary mixed product, use the units and degree-one zero-cycles on the unwanted factors. These operations identify a direct summand and its dual, and preserve representability by cycles. The converse follows by taking equal multiplicities.

\subsection{One integer for all residue extensions}
\begin{corollary}\label{ab}
Suppose that after some finite extension the cohomology of $X$ is a direct summand, by algebraic correspondences, of a finite sum of Tate twists of the cohomologies of abelian varieties. It suffices to have the retraction in one rational $\ell$-adic realization. There is one integer $D>0$ such that for all $r\ge1$, all finite extensions and every $\ell\ne p$, multiplication by $D^r$ kills the integral Tate cokernel. Outside the primes dividing $D$ and $p$ all complementary fixed pairings are perfect. This applies to every fixed finite list of abelian varieties and curves over a finite field and to all their mixed products.

Over $\C$ the same bound for integral Hodge holds for direct summands by correspondences of sums of twists of cohomologies of CM abelian varieties.
\end{corollary}
\begin{proof}
The external rational inputs are the CM Hodge theorem of OpenAI \cite[Theorem 1.1]{CM} and its finite-field consequence by Milne \cite[Theorem 3.1]{MilneNew}. Products of abelian varieties are abelian varieties. Tensoring the retraction thus proves rational surjectivity on all powers over multiples of the defining extension, and trace gives all extensions. Frobenius on abelian varieties is semisimple, hence so is its power on the summand, and therefore so is Frobenius itself. For a curve use a rational point after extension, the Abel map and its inverse on $H^1$ induced by the Poincar\'e bundle and the Jacobian polarization. The two remaining degrees are Tate.

In the chosen realization the middle fixed space over $k_m$ has full rank and perfect rational pairing. Choose integral cycles with intersection determinant $d_0\ne0$ there. Thus \eqref{allbound} permits $D=m|d_0|U_0$, with $U_0$ the product of the prime-power torsion exponents of geometric cohomology away from $p$, finite by Gabber. Over $\C$ tensor the retraction and use Theorem~\ref{hod}.
\end{proof}

\section{Binary factorizations}
For even $d$ let $X$ be the smooth variety of ordered pairs of degree-$d$ binary forms whose product lies in a prescribed $d$-dimensional subspace of the degree-$2d$ forms. Its dimension is $n=d-1$. We use the rational theorem and the projectors of \cite{E}. The even cohomology has algebraic dual bases, and the odd cohomology consists of the self-dual middle pieces $W_i$. At a very general point the Hodge group acts on these pieces through the independent product $\prod_i\Sp(W_i)$.

\begin{corollary}
For each even $d$ the integral Hodge conjecture on the powers of a very general $X$ holds away from a fixed finite list of primes. One may take the primes of cohomological torsion, the denominators of the algebraic dual bases and middle projectors, and any primes of failure of their integral orthogonal splitting and perfect pairings. Only single factors and pairs are required. The same conclusion holds for independent mixed parameters. For the generic arithmetic fibre the corresponding integral $\ell$-adic Tate assertion holds at every remaining prime, over every finite extension.
\end{corollary}
\begin{proof}
Outside the indicated list the inverse alternating forms are integral cycles in the sense of cycle classes over the local ring, by the projected diagonal. Integral tensors fixed rationally by a split symplectic group are spanned over that ring by matchings. Indeed an integral fixed tensor remains invariant for the group scheme by flatness. Reduce to the algebraic closure of the residue field. In even length, identify half the positions with duals and apply symplectic Schur--Weyl duality over an infinite field \cite[Theorem 1.4]{DDH}. The Brauer generators lift to the same matchings. Saturation and Nakayama give the integral assertion as in Lemma~\ref{polar}. Odd length has no rational invariants. Apply this independently on all pieces. The rational Tate spaces over the arithmetic generic point and its finite extensions are these very same invariant spaces by \cite{E}. Integral comparison and the same spanning computation give the result.
\end{proof}

\begin{corollary}
Take a number-field fibre, or a finite tuple of them, with full common-similitude algebraic group at one coefficient prime as in \cite{E}. At a Dirichlet-density-one set of good places the reductions satisfy rational Tate on all mixed powers over all finite residue extensions, including the crystalline assertion. At each such place a single finite prime set suffices for integral Tate with perfect pairings on every mixed power over every residue extension.
\end{corollary}
\begin{proof}
Spread the projectors, dual bases and their identities after omitting finitely many places. The direct sum of the normalized middle pieces together with the Tate line has connected algebraic group at the given prime. Serre's maximal Frobenius torus theorem \cite[Theorems 3.6--3.7]{Pink} gives a density-one set where the connected Frobenius torus is maximal. Equivalently, one eigenvalue from each reciprocal pair on the weight-one normalized pieces, together with $q$, is multiplicatively independent modulo roots of unity. Indeed these are the independent coordinates of the diagonal common-similitude torus. The assertion is about algebraic numbers, hence holds in all realizations by the trace comparison applied with the projectors. The characteristic polynomial on each piece is separable.

A fixed eigenword must pair each occurrence with its reciprocal in the same piece. All such tensors are generated by the projected graphs $P_iF^jP_i$, $0\le j<\dim W_i$, and the Tate classes. Polynomial interpolation in Frobenius isolates each ordered reciprocal pair over a splitting field. The span descends. For the integral assertion one can omit the same splitting and torsion primes as in the preceding corollary, the residue characteristic and the divisors of the discriminants of the untwisted middle polynomials. The interpolation matrices are then invertible over the splitting integers. Duality pairs the reciprocal lines perfectly. The primes of the discriminants may depend on the place, while every power and every finite residue extension use the same list at that place.
\end{proof}

The first two threefold ranks in this example are $52$ and $54$. Thus a list of $106$ middle graph correspondences suffices at the indicated reductions, with the algebraic even classes. The same argument applies whenever there are independent standard symplectic factors with algebraic projectors and split Tate complement, including the resolved example with ranks $46$ and $50$ once the corresponding full group at one coefficient prime is given.

\begin{corollary}\label{lev}
For very general even $d\ge4$ binary factorizations, one integer $D>0$ makes $D^r M^cH^j(X^r,\Z)$ supported in codimension at least $c$ whenever $j-2c\le 2d-5$. For independent mixed products take the minimum of these bounds. Elliptic factors impose no restriction.
\end{corollary}
\begin{proof}
Each nonzero short rational factor in Theorem~\ref{conc} has nonnegative $j_b-2c_b$, so every such difference is at most $j-2c$. Apply the rational support theorem of \cite[\S10]{E} only to these short factors and absorb their denominators as in Section~\ref{fil}.
\end{proof}

\subsection{Reciprocal eigenvalues}
The same method applies to symmetric pairings and identifies what is required of eigenvalues fixed by inversion.

\begin{proposition}\label{recip}
Over a finite field suppose rational algebraic projectors split cohomology into a Tate part with dual algebraic bases over the base field and self-dual middle pieces $W_i$. On each piece suppose the eigenvalues are distinct, in pairs $\alpha,q^n/\alpha$, with possibly one additional $q^{n/2}$ for even $n$. Suppose the chosen $\alpha$ from every pair, together with $q$, are multiplicatively independent modulo roots of unity across all pieces. Rational Tate on all powers over all extensions is then equivalent to algebraicity over the base field of the additional lines.

When it holds, the numerical cycle spaces on all powers are unchanged by extension even to the algebraic closure. Their dimensions give the zeta pole orders over finite extensions. Numerical and homological equivalence coincide and
\[
               \End_{\rm num}(W_i)=\Q[F_i].
\]
These statements include crystalline cohomology in the convention of Section~\ref{ext}. Outside a finite set of coefficient primes the base-field cycles generate the integral fixed lattices on every power over every extension, with perfect pairings.
\end{proposition}
\begin{proof}
The additional lines are themselves Tate classes and are isolated by the rational spectral idempotents at $q^{n/2}$. Remove them by adjoining the given representatives to the list. On the remaining pairs the preceding interpolation proves the assertion in one realization. The characteristic polynomials on the summands are recovered from the rational intersection traces of the projectors composed with powers of Frobenius. Alternatively the nonzero intersection determinant of Corollary~\ref{all} transfers all ranks and pairings. In each degree choose a rational cycle basis from the graph products and a complementary one. The determinant is nonzero, so coordinates of further rational cycles over any extension are rational by intersection. This proves the assertion over $\Q$, since each geometric cycle descends to a finite field. The perfect pairings identify numerical with homological equivalence. Purity and semisimplicity give the pole orders. The centralizer on a single piece is the polynomial algebra in its simple-spectrum operator, and its basis of powers is algebraic. Integral generation follows by omitting the discriminants, the denominators of the splitting and dual cycles, torsion primes and the characteristic, as in the preceding proof.

In even dimension this also constructs the top exterior tensor on each even-rank orthogonal piece without an additional line. The skew-adjoint operator $F_i-q^n F_i^{-1}$ gives a nondegenerate alternating form by composition with the symmetric pairing. Its top exterior power is nonzero, and duality gives an algebraic generator on the corresponding power. The inverse is a polynomial in $F_i$.
\end{proof}

\subsection{An explicit integer from the degree}
For $d=2e$ set
\[
 \begin{split}
 B_a&=\left(\binom{d+1}{d-a+j-i}\right)_{0\le i,j\le a},
 \quad 0\le a< e,\qquad U=\operatorname{lcm}_{0\le a< e}|\det B_a|,\\
 \theta_i&=(d-i)^2-i,\qquad
 V=\operatorname{lcm}_{e<i\le d}\left|\prod_{\substack{e<j\le d\\j\ne i}}
                              (\theta_i-\theta_j)\right|.
 \end{split}
\]
Use zero for out-of-range binomial coefficients and one for an empty product.

\begin{theorem}\label{explicit}
For very general binary factorizations the integral Hodge cokernel on $X^r$ is killed by $(UV^2)^r$. At the arithmetic generic point this same integer kills the integral Tate cokernel over every finite extension, for every $\ell$. All exceptional primes are at most $d+e-1$ for $e\ge2$, and at most $3$ for $e=1$. For a very general complex binary threefold the even denominator $U$ may be replaced by one, and $V=2$. Section~\ref{three} removes the remaining prime.
\end{theorem}
\begin{proof}
Integral weak Lefschetz in homology below $n$ and duality show that all cohomology is torsion-free, including the middle degree by the universal coefficient theorem. In degrees $2a<n$ use $x^i y^{a-i}$ for the two hyperplane classes $x,y$. Their pairing with $x^{a-j}y^{n-2a+j}$ is $B_a$, by integration against $(x+y)^{d+1}$. The binomial determinant is
\[
 \det B_a=\prod_{i=0}^a
 \frac{(d+1+i)!\,i!}{(d-a+i)!\,(a+1+i)!}.
\]
Indeed for the size-$s$ matrix $(\binom{m}{b+j-i})$ the analogous product with $0\le i<s$ starts with $1,\binom mb$ in sizes zero and one. Substitution gives the adjacent-minor identity
$D_s(b)D_{s-2}(b)=D_{s-1}(b)^2-D_{s-1}(b-1)D_{s-1}(b+1)$, with triangular matrices at $b=0,m$. Thus $U$ clears all even dual bases. Subtract the even components of the diagonal to obtain a middle projector with denominator dividing $U$.

On middle cohomology alone the integral Johnson adjacency correspondence has eigenvalues $\theta_i$ for $e<i\le d$ by \cite[\S3]{E}. Interpolate on just this list, then compose once with the middle projector. The resulting pair tensors have cycle denominators dividing $UV$, and the projectors on the middle lattice have denominators dividing $V$. In fact $\theta_i-\theta_j=(j-i)(2d+1-i-j)$, so their prime divisors are at most $d-2$ when the list has at least two entries.

Work locally over $\Z_\ell$ in a K\"unneth component with $2s$ middle positions. For these positions multiply by $V^{2s}$ and project to each ordered choice of summands. The result lies in the tensor product of the lattices $L_i=W_i\cap H^n(X,\Z_\ell)$ since these intersections are saturated. Each $L_i$ is contained in a self-dual lattice in $W_i$. Indeed in alternating elementary-divisor bases, divide one member of each pair by its pairing scalar. The integral matching argument on these larger lattices writes the result as an integral combination of the same inverse forms, with coefficient tensors in the untouched even positions. It costs $(UV)^s$ to realize the pair tensors and at most $U^{r-2s}$ for the other positions. This divides $(UV^2)^r$ after including $V^{2s}$. The even and odd decompositions hold over the arithmetic field by comparison and \cite[Theorem 1.1]{E}. Over $\C$ the local assertions imply the integral bound by localization at every prime.

For $d=4$ one can also use lines. Over the first $\PP^4$ the five bilinear equations form a map $\OO^5\to\OO(1)^5$. Its rank drops to at most three somewhere. Indeed the universal degeneracy class $c_2^2-c_1c_3=50x^4$ of the difference of these bundles would vanish if this locus were empty, by the Thom--Porteous formula \cite[\S14.4]{Fulton}. The kernel gives a line in the second factor. Exchange gives a line in the first factor as well. These lines are integral duals to the two divisor classes. A point gives the remaining dual. The lines here are geometric cycles. We handle their fields of definition below.
\end{proof}

\section{Integral Hodge on every power of the threefold}\label{three}
For $d=4$ the factor exchange $\tau$ acts on the middle cohomology with a negative space of dimension $52$ and a positive space of dimension $54$ \cite[\S\S3, 7]{E}. The two rational projectors involve division by two. The two graphs, of the identity and of $\tau$, are better suited to the integral lattice.

\begin{maintheorem}\label{fullthree}
The integral Hodge conjecture holds in every codimension on every power of a very general binary factorization threefold. Classes on single factors and the graphs of the identity and the factor exchange on pairs generate integrally by exterior products and permutation. The same holds on mixed products of independent very general threefolds.

Over the arithmetic generic field $K=\Q(\operatorname{Gr}(4,9))$, the integer $25$ kills the integral Tate cokernel in all codimensions on all powers, simultaneously over every finite extension and at every prime. Over $K$ itself the only exceptional prime is five. At that prime the cokernel over all codimensions has exponent $5$ for $r=1$ and $25$ for every $r\ge2$, attained in codimension four for $r\ge2$. In codimension two on one copy the cokernel is
\[
                   (\Z/5\oplus\Z/5)\otimes\Z_\ell .
\]
\end{maintheorem}

We first give the invariant theory behind the prime two. A matching of $r$ vectors is a product of bilinear pairings using every position once. Each pair can independently use either of the two forms under discussion.

\begin{lemma}\label{fusioninv}
Let $(W,\omega)$ be a symplectic space of dimension $2n$ over an algebraically closed field, including characteristic two. Suppose $N^2=0$ and $\omega(Nx,y)$ is alternating of rank $m\le n$. The dimension of the span of matchings with
\[
                         \omega(x,y),\qquad \omega(Nx,y)
\]
equals the dimension of multilinear invariants of $\Sp_m\times\Sp_{2n-m}$ on $r$ copies of its orthogonal sum of standard modules in characteristic zero.
\end{lemma}

\begin{proof}
Write $U$ for a symplectic space of dimension $m$ with form $\sigma$. Use $Y:U\to W$ and its adjoint $Y^*$, defined by $\sigma(u,Y^*x)=\omega(Yu,x)$. Let
\[
      Z_a=\{Y:Y^*\!Y=aI\},\qquad B=\Sp(W)\times\Sp(U).
\]
For $a=0$ these are maps with isotropic image. There is a full rank $Y_0\in Z_0$ with $N=Y_0Y_0^*$. Indeed $\ker N=(\operatorname{im}N)^\perp$ and the image is isotropic. The alternating form on $W/\ker N$ identifies it isometrically with $U$. Take $Y_0$ adjoint to this quotient map. All full rank points of $Z_0$ form one $\Sp(W)$-orbit by extension of isometries. At $a=1$ the image is a symplectic summand.

We will show that $B$-invariant functions on $Z_0\times W^r$, multilinear in $x_1,\ldots,x_r$, have the same dimension as for $Z_1$ and are generated in that multidegree by the indicated matchings with $N=YY^*$. Evaluation at $Y_0$ is injective by density. At $Z_1$ evaluation gives the invariants of the stabilizer $\Sp_m\times\Sp_{2n-m}$, since the space of symplectic frames is the homogeneous space of this smooth stabilizer in $B$. These last invariants have characteristic-independent dimension by good filtrations of tensor products and their formal characters.

\smallskip
\noindent\emph{The isotropic equations.}
The $\binom m2$ entries above the diagonal of the pulled-back form, namely $\omega(Ye_i,Ye_j)$ for $i<j$, are a regular sequence in the polynomial ring of maps. In fact every image extends into an isotropic $m$-plane. The bundle $\operatorname{Hom}(U,\mathcal S)$ over the isotropic Grassmannian with tautological bundle $\mathcal S$ maps properly onto $Z_0$ and is an isomorphism on full rank maps. Its dimension is $2nm-\binom m2$. The equations have independent differentials at full rank by varying the columns against dual vectors. This proves that $Z_0$ is an integral complete intersection. The rank-$j$ stratum has dimension
\[
                  j(2n-j)-\tbinom j2+jm ,
\]
so the complement of full rank has codimension $2(n-m+1)$ and $Z_0$ is normal.

The coordinate ring of $Z_0$ has a good filtration for $\Sp(W)\times\mathrm{GL}(U)$ in every degree. Indeed normality identifies it with the functions on the bundle above. Apply the characteristic-free Cauchy filtration \cite[Theorem III.1.4]{ABW} to $\Sym(U\otimes\mathcal S^\vee)$. Its factors are
$\mathbb S_\lambda U\otimes\mathbb S_\lambda\mathcal S^\vee$ for partitions of length at most $m$, with $\mathbb S$ the Schur functor giving the induced module. Taking sections on the second factor gives $\nabla_\lambda$ for $\Sp(W)$ with no higher cohomology. To see this, refine the isotropic plane to a full isotropic flag. Inducing the line of weight $\lambda$ first on the flag of the plane gives $\mathbb S_\lambda\mathcal S^\vee$, with the other Levi factor of weight zero. Kempf vanishing on the fibres and then on the full flag proves the assertion \cite[II.4]{Jantzen}.

We use the restriction theorem from $\mathrm{GL}$ to its symplectic subgroup \cite[proof of Theorem 3.9]{Donkin}, valid also in characteristic two. It preserves good filtrations. Thus the filtered pieces just obtained are good for $B$, also after tensoring with the multilinear functions on $W^r$. Filtering the coordinate ring of $Z_1$ by degree in $Y$ gives the coordinate ring of $Z_0$ as associated graded. Indeed homogenize the equations to $\omega(Ye_i,Ye_j)=t^2\sigma(e_i,e_j)$. The sequence starting with $t$ is regular by the preceding calculation, hence so is the homogeneous sequence with $t$ last. There is no $t$-torsion. Invariants pass onto the successive quotients by the vanishing of first cohomology for good filtrations. This proves equality of dimensions, degree by degree for the associated graded. In each case the total invariant space injects by evaluation into the finite-dimensional multilinear space.

\smallskip
\noindent\emph{Lifting the invariants.}
Write $P$ for the polynomial ring of maps and $I$ for the isotropic ideal. We check both lifts in the calculation of the invariants. These checks matter in characteristic two.

First $I^j/I^{j+1}$ is the tensor of the coordinate ring of $Z_0$ with $\Sym^j(\bigwedge^2 U)$ by the regular sequence. The latter has a good $\mathrm{GL}(U)$ filtration, as verified below. Descending in $j$ in each polynomial degree shows that $I$ has a good filtration for $\Sp(W)\times\mathrm{GL}(U)$. After restriction and tensoring with multilinear functions this gives the lift of $B$-invariants from $Z_0$ to all maps.

Next consider the pairings among the $m+r$ vectors $Ye_i,x_j$ in $W$. For any space $E$ of column labels the Gram map
\[
 \Sym(\textstyle\bigwedge^2 E)\longrightarrow
      \mathbf k[\operatorname{Hom}(E,W)]^{\Sp(W)}
\]
over the ground field $\mathbf k$ is onto by the symplectic fundamental theorem \cite[\S6]{DCP}. Its source and kernel have good $\mathrm{GL}(E)$ filtrations. Here are details for the kernel. Replace $W$ first by a symplectic space $W'$ containing it, of dimension at least $\dim E$. Every alternating Gram matrix is then possible, so the map for $W'$ is an isomorphism. Apply the natural Cauchy filtration to the two polynomial rings. Taking symplectic invariants preserves the filtrations and their quotients by the restriction theorem. A Schur factor $\mathbb S_\lambda (W')^\vee$ has an invariant line precisely for even column lengths, and otherwise has no invariants. Indeed on full flags the open symplectic orbit consists of flags with every even step nondegenerate, by successive orthogonal splitting into planes. Its stabilizer contains the torus scaling each symplectic pair reciprocally, forcing $\lambda_{2i-1}=\lambda_{2i}$. An invariant section is determined by one value. Products of the principal Pfaffians of the flag vectors give a nonzero section in every allowed shape. They restrict to the same sections on $W$ for lengths at most $\dim W$. Thus the filtered restriction is onto on every graded piece that survives and its kernel is filtered by the remaining $\mathbb S_\lambda E$. This also proves the claimed source assertion. Here the length of a partition is the number of rows.

Take $E=U\oplus\mathbf k^r$. Restrict the kernel filtration to the Levi blocks and then to $\Sp(U)$, keeping the desired multidegree on the last $r$ columns. The vanishing of first cohomology gives the second lift, to an $\Sp(U)$-invariant polynomial in the formal Gram entries. Set the $Y,Y$ entries to zero, an equivariant substitution. The mixed entries are now $r$ covectors on $U$, and the $x,x$ entries are scalars. Applying the symplectic fundamental theorem again gives just $\omega(x_i,x_j)$ and $\sigma(Y^*x_i,Y^*x_j)$. Taking the multilinear part gives the asserted matchings.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fullthree}]
Put $L=H^3(X,\Z)$ with the unimodular cup form $\omega$. On $L/2L$ put $N=1-\tau$. Its square is zero and $\omega(Nx,y)$ is alternating, since $\tau$ is self-adjoint and $\omega(\tau x,x)=0$ integrally. We claim
\[
                              \operatorname{rank}N=52.
\]
The rank over $\Q$ is $52$, giving the upper bound by reduction. For the reverse inequality use the equivariant cohomology spectral sequence over $\F_2$, inverting the degree-one generator of the cohomology of the group of order two. The exchange is free, since at a fixed point the differentials of the five symmetric equations depend on only four tangent coordinates. Thus equivariant cohomology is the cohomology of the finite-dimensional quotient and vanishes after localization. The second page in each row after localization is $\ker(1-\tau)/\operatorname{im}(1-\tau)$ tensored with the Laurent ring, by the periodic resolution. In degrees two and four this is zero since the two hyperplanes are exchanged and the duals are exchanged. Degrees zero and six each contribute rank one. Hence the middle row has rank at most two. Indeed over the fraction field every differential involving the middle row uses a dimension outside it and there are only two such dimensions. This gives $106-2\operatorname{rank}N\le2$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=west,text=Ink] at (0,4.68){$H^3(X,\F_2)$ with $N=1-\tau$ and $\omega$ the cup form};
\begin{scope}[shift={(0,0)}]
\foreach \a/\b/\c/\lab in {0/4.88/Blue/{\operatorname{im}N},4.88/6.32/Ochre/{},6.32/11.2/Teal/{L/\ker N}}{
\draw[draw=\c,fill=\c!9,thick](\a,2.05)rectangle(\b,2.88);}
\node[text=Blue] at (2.44,2.45){$\operatorname{im} N\quad(52)$};
\node[text=Ochre] at (5.60,2.45){$2$};
\node[text=Teal] at (8.76,2.45){$W/\ker N\quad(52)$};
\draw[->,thick,Ink](8.76,2.96) .. controls (8.76,4.16) and (2.44,4.16) .. (2.44,2.96);
\node[above] at (5.6,3.90){$N$ induces an isomorphism};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},Ink](0,1.93)--(6.32,1.93);
\node at (3.16,1.45){$\ker N=(\operatorname{im}N)^\perp$};
\node[text=Teal] at (8.76,1.45){$\omega(Nx,y)$ is perfect here};
\draw[Ink!40] (0,1.04)--(11.2,1.04);
\node at (5.6,.59){$\omega(x_1,x_3)\,\omega(Nx_2,x_4)
  \ =\ \omega(x_1,x_3)\,\sigma(Y^*x_2,Y^*x_4)$};
\end{scope}
\end{tikzpicture}
\caption{The two-form calculation on $W=H^3(X,\F_2)$. The unlabelled quotient of dimension two is $\ker N/\operatorname{im}N$. The map $Y$ identifies a symplectic $52$-space with the isotropic image as vector spaces, with $YY^*=N$. The bottom pairing uses the adjoint map to recover the second form. The two graphs generate the invariant tensors by matchings even though their half-sum on the middle lattice is nonintegral.}
\end{figure}

Identify tensors with forms by duality on $L$. In characteristic zero the pairings $\omega$ and $\omega((1-\tau)\cdot,\cdot)$ span the two separate forms. Their matchings generate the rational invariant space by \cite{E,DCP}. Lemma~\ref{fusioninv} shows that the reductions of these integral matchings have dimension equal to its rational dimension. Saturation and Nakayama give generation at two. At the odd primes the splitting is integral and the earlier symplectic argument applies. Consequently the integral invariants on the middle positions are generated by the two graphs after removing their even parts. The lines and a point constructed in Theorem~\ref{explicit} provide integral cycles for the even bases and their duals. This proves the complex assertion. For independent parameters take the tensor of the separate saturated spans.

Over the generic field the same integral lattice calculation applies by comparison and \cite[Theorem 1.1]{E}. Over any field where one of the lines is defined its exchange gives the other, and a point on it gives the degree-one class. All the cycles then exist over that field. The locus of rank at most three in the first $\PP^4$ carries a zero-cycle of degree $50$, by the localized degeneracy class in \cite[\S14.4]{Fulton}. At each of its closed points the kernel contains a two-plane over the residue field. Thus after any finite extension, tracing the representatives from the points of this zero-cycle and taking the indicated integer combination gives the multiplier $50$, independently of the power.

Finally the total incidence over the full Grassmannian, allowing singular fibres, is a Grassmann bundle over $\PP^4\times\PP^4$. The chosen four-plane must contain the specified product line. Every cycle on the generic fibre extends by closure, and the integral Grassmann bundle formula generates the total Chow ring by the two hyperplanes and the Chern classes of the universal quotient of the nine-space by the four-plane. This quotient is constant on the generic fibre. Consequently the image in degree four is precisely the ambient lattice. In the basis dual to the two divisors its columns are
\[
                    \begin{pmatrix}5&10&10\\10&10&5\end{pmatrix},
\]
by integration against $(x+y)^5$. The entries have gcd $5$ and the maximal minors have gcd $25$. Thus the two Smith factors are both $5$. The top degree is generated up to the same multiplier, for $\int_X x^3=5$. Over $\Z_\ell$ for $\ell\ne 5$ we can therefore remove all the even components of the two graphs over $K$ itself. This proves integral surjectivity at those primes over all finite extensions. At five the trace multiplier $50$ is a unit times $25$.

\smallskip
\noindent\emph{Sharpness on the square.}
Put $h=x+y$, the hyperplane of the product form. On codimension-four classes on $X^2$ use the integral functional
\[
               \Lambda(z)=\int_{X^2} z\, h_1(h_2-h_1)
\]
with subscripts denoting the factors. For every cycle over $K$ its value is divisible by $25$. We justify this even for cycles which do not come by restriction from the ambient product.

Over the open of $(\PP^4\times\PP^4)^2$ where the two product lines differ, the universal incidence of pairs is a Grassmann bundle. The four-plane must contain their rank-two span, and the relative quotient bundle again comes from the parameter space. Extend a generic cycle by closure and restrict to this open. The Grassmann bundle formula and localization on the ambient product show that on the generic fibre the cycle is a sum of an ambient class and a class supported where the product lines agree. On that support $h_2-h_1$ restricts to zero because the two maps to $\PP^8$ agree. On the ambient part every contributing integral is a product of two triple intersections of hyperplanes, each divisible by five.

Let $u\in H^4(X_{\bar K},\Z_5(2))$ be dual to $x$ and pair to zero with $y$. It is fixed by Galois, since the two divisor classes are a fixed basis. Then $\Lambda(u\boxtimes u)=1$. This gives an element of order $25$ in the cokernel by the upper bound. It even splits off a cyclic summand by reducing $\Lambda$ modulo $25$. Pullback by the projection onto the first two factors preserves its order on any higher power, since the projection has a section obtained by repeating the first factor. Pullback along this section preserves cycle classes by refined intersection. This proves the theorem.
\end{proof}

\begin{corollary}\label{trace25}
For a finite extension $L/K$, the exponent at five on each $X_L^r$ with $r\ge2$ is divisible by $25/\gcd(25,[L:K])$. In particular integral Tate on the square forces $25\mid[L:K]$. The gcd of degrees of finite extensions giving integral Tate at five on all powers has five-part $25$.
\end{corollary}
\begin{proof}
Trace the class used above back to $K$. For the upper bound on the gcd use the zero-cycle of degree $50$ on the locus of lines.
\end{proof}

\subsection{Arbitrarily large exponents}
The two product lines on the square have a useful replacement on the higher powers. The Vandermonde determinant of the product hyperplanes vanishes on the locus of linearly dependent products. This gives many independent obstructions, including ones whose order grows with every additional factor up to half the degree.

\begin{maintheorem}\label{square}
Let $d=2e$, with $d+1$ a power of a prime $q$, and take the arithmetic generic binary factorization variety over $K_d=\Q(\operatorname{Gr}(d,2d+1))$. Write $C_r$ for the direct sum over all codimensions of the integral Tate cokernels on its $r$th power at $q$. For $1\le t\le\min(r,e)$ there is a surjection
\[
 C_r\ \longrightarrow\
 (\Z/q^t\Z)^{\,b_t},\qquad
             b_t=\prod_{i=0}^{t-1}\binom{e+1-i}{2}.
\]
In codimension $tn-\sum_i a_i$ there are $\prod_i(a_i-i+1)$ such coordinates for each ordered tuple $i\le a_i<e$, $0\le i<t$, with all these coordinates independent. Integral Tate over a finite extension in every codimension on $X^r$ forces its degree to be divisible by $q^{\min(r,e)}$.

If $d+1=q$ is prime, these quotients split and
\[
 \operatorname{exp}(C_r)=q^r\quad(1\le r\le e),\qquad
             q^e\mid\operatorname{exp}(C_r)\mid q^r\quad(r\ge e).
\]
The upper bound $q^r$ holds over every finite extension. For $d=4$ Theorem~\ref{fullthree} gives the exponent also for $r>e$.
\end{maintheorem}
\begin{proof}
Use positions $0,\ldots,t-1$ and put $h_i=x_i+y_i$. Consider the top intersection functionals on $X^t$ defined by the classes
\begin{equation}\label{vand}
 V_{a,k}=\det(h_i^j)_{0\le i,j<t}
       \prod_{i=0}^{t-1}h_i^{k_i}x_i^{a_i-i-k_i},
 \qquad 0\le k_i\le a_i-i,\quad i\le a_i<e .
\end{equation}
Every value on cycles over $K_d$ is divisible by $q^t$. Indeed on the independent locus the incidence over $(\PP^d\times\PP^d)^t$ is a Grassmann bundle of $d$-planes containing the $t$ product lines. The quotient bundle is pulled back from the parameter Grassmannian. As on the square, closure, the Grassmann bundle formula and localization express any cycle over $K_d$ as an ambient class plus cycles supported on the dependent locus. For the ambient part every top monomial on each factor integrates to an interior binomial coefficient of order $d+1$, divisible by $q$ since $(1+z)^{d+1}=1+z^{d+1}$ in characteristic $q$.

On any integral subvariety of the dependent locus one can choose a common $(t-1)$-plane containing the product lines over its function field. Take the closure of its graph in the product with the Grassmannian. On the resulting proper birational model each product line lies in the same rank-$(t-1)$ bundle. Consequently each $h_i$ satisfies the same monic Chern polynomial of degree $t-1$. The last column of the determinant in \eqref{vand} is a combination of the others. This identity of Chern class operators suffices by the projection formula, even on a singular support. For $t=1$ the dependent locus is empty.

By integral weak Lefschetz the classes $h^j x^{a-j}$, $0\le j\le a<e$, give integral bases in their respective degrees, by triangular change from $x,y$. Their duals are Galois fixed after twist. For each $(a,k)$ take the exterior product of the duals corresponding to $j=i+k_i$ in position $i$. The matrix of the functionals on these tensors is integral triangular with diagonal one. Indeed the identity permutation gives precisely the indicated monomial. At the first index moved by any other permutation $\pi$ the degree in that position increases, from $a_i$ to $a_i+\pi(i)-i$. Thus it can pair only with a lexicographically larger tuple of degrees. Terms beyond the chosen degrees do not contribute. This proves the simultaneous surjection after reduction modulo $q^t$. Counting the two indices at position $i$ gives the stated product. For $r>t$ use pullback along the section repeating the first factor, which is split by projection. Trace to $K_d$ proves the extension-degree assertion.

For $q=d+1$ prime the matrix $B_a$ of Section~8 divided by $q$ is invertible modulo $q$. Its entries up to row and column signs are the reciprocals of $d-a+j-i$ in $\F_q$, since $\binom ql/q\equiv(-1)^{l-1}/l$. This is a Cauchy matrix on two disjoint lists of distinct residues. Thus $q$ clears the even duals, including the top class, at this prime. All the middle interpolation differences are units at $q$. The proof of Theorem~\ref{explicit} now gives the upper bound $q^r$ on every power. For $r=t$ the preimages of a basis of the quotient therefore give a splitting, which pulls back to every $r\ge t$.
\end{proof}

In particular for $q=7$ the generic fivefold gives exponents $7,49,343$ on its first three powers. For the threefold the square has at least three direct summands of order $25$, two in codimension four and one in codimension five.

\section{The integral lattice on the square}\label{squares}
We give the entire integral Tate cokernel of the generic square by an integer matrix for every even $d=2e$. Determining the target lattice is essential here. The Johnson adjacency eigenvalues on distinct rational summands can coincide modulo small primes. We first find an integral basis using local intersections of vanishing spheres.

On squarefree product forms, a factorization is a $d$-subset of the $2d$ roots. Let $J_t$ denote the closure of pairs at distance $t$, where distance counts the replacements needed to pass from one subset to the other. Thus $J_0$ is the diagonal and $J_d$ is the graph of exchange.

\begin{maintheorem}\label{integralJohnson}
For every smooth complex binary factorization $X$ of even degree $d$, the operators
\[
                    J_0,J_1,\ldots,J_{e-1}
\]
on $H^{d-1}(X,\Z)$ form a basis of a saturated sublattice of its endomorphism ring. At a very general point they give the whole integral ring of Hodge endomorphisms. Over $K_d$ and all its finite extensions they give a $\Z_\ell$-basis of the Galois endomorphisms for every $\ell$.
\end{maintheorem}
\begin{proof}
Rationally the last two rings have dimension $e$ by \cite[Theorem 1.1 and \S5]{E}, since the middle pieces are distinct standard representations. The correspondences give flat sections over the connected smooth locus. Indeed the relative incidences are finite over the product form space and their fibres have the expected dimension, with multiplicity one on the squarefree open. Integral comparison therefore reduces the assertions to primitivity on one nearby smooth complex fibre. For $e=1$ use the identity.

Put $g=e+1$ and $h=e-1$. Choose a monic polynomial $F_0=D_0^2 H_0$ with $g$ distinct double roots $\alpha_i$ and $2h$ remaining simple roots, all finite. Near $F_0$ let $\rho_i(F)$ be the critical point near $\alpha_i$, and set $u_i(F)=F(\rho_i(F))$. The functions $u_i$ are local coordinates transverse to the $g$ discriminants since their differentials are evaluations at the $\alpha_i$. On the factorization cover where each pair splits between the two factors, the local equations are
\[
                              z_i^2=u_i(F).
\]
In fact the Morse coordinate in the polynomial variable at each critical point gives the two roots by a choice of square root, absorbing a constant sign. Select an $h$-subset $T$ of the simple roots for the first factor. This gives one copy of the same chart for each $T$.

\smallskip
\noindent\emph{A section with two intersecting spheres.}
We construct an affine $(d-1)$-plane of monic polynomials through $F_0$ cutting out an $A_2$ singularity in each chart. The projective closure is an allowed linear section. Take $g-1$ directions $B_j$ whose evaluation vectors form a basis of $\sum v_i=0$ in $\C^g$, and $h$ directions $A_k$ with all evaluations zero. Use coordinates $s_j,t_k$ and write $A(t)=\sum t_k A_k$. On the section eliminate $s$ using the projection of the $g$ equations to that hyperplane. The solution begins in degree two in $(z,t)$. The remaining equation, their sum, has quadratic part
\begin{equation}\label{a2quad}
          \sum_i z_i^2+\sum_i\frac{A(t)'(\alpha_i)^2}{2 F_0''(\alpha_i)} .
\end{equation}
Indeed for a small change $B$ in $F_0$ the critical value starts with $B(\alpha_i)-B'(\alpha_i)^2/(2F_0''(\alpha_i))$.

The derivatives of directions vanishing at the $\alpha_i$ can be prescribed independently by interpolation in degree $<2d$. Choose the derivative vector $v$ of $A_1$ isotropic for the second form in \eqref{a2quad}, supported on just two indices. Choose the other $h-1$ derivative vectors orthogonal to it, spanning a nondegenerate space on the remaining indices. The radical is then the $t_1$-axis. We can arrange a nonzero cubic there. Replace $A_1$ by $A_1+D_0^2 L$ for a polynomial $L$ of degree at most one. This preserves the first jets and the eliminated quadratic terms, since $2g+1<2d$. For $B=t_1 A_1+O(t_1^2)$ the critical point moves by $-t_1 v_i/F_0''(\alpha_i)+O(t_1^2)$. Thus the change in the cubic coefficient of the sum of critical values is
\[
               \sum_i D_0'(\alpha_i)^2 L(\alpha_i)
                                  v_i^2/F_0''(\alpha_i)^2 .
\]
The eliminated directions have zero sum of evaluations and contribute no further change. The two relevant values of $L$ are independent. This proves the assertion about the cubic.

Translate the plane in a direction whose evaluations have nonzero sum. The translation parameter can be solved for as a holomorphic function of $(z,t)$ with the same quadratic and radical cubic up to a common nonzero scalar. Solving the transverse critical equations, completing squares in the nondegenerate variables and taking a cube root of the remaining unit puts this function in the form
\[
                    w^3+y_1^2+\cdots+y_{d-1}^2 .
\]
In the fibre at a small nonzero $\epsilon$, take two straight segments between the three roots of $w^3=\epsilon$ meeting at one endpoint. Above each segment use $y=\sqrt{\epsilon-w^3}\,v$ with $v\in S^{d-2}\subset\mathbb R^{d-1}$. The real spheres collapse at the endpoints, giving smooth $(d-1)$-spheres. In the $y$ coordinates at the common endpoint their tangent spaces are distinct complex rotations of $\mathbb R^{d-1}$ by half the respective angles, hence transverse. Orient them to give intersection one. These compact local cycles persist under a further small perturbation to a globally smooth section, using local smooth trivializations on neighbourhoods of the spheres. All the copies can be identified throughout by changing only the residual subset.

\smallskip
\noindent\emph{Integral detection.}
Denote the two spheres in chart $T$ by $\delta_T,\gamma_T$. Fix $T$ and for each $0\le a\le h$ take $T_a$ at residual distance $a$ from $T$. Then
\[
  \langle J_t\delta_T,\gamma_{T_a}\rangle=
   \begin{cases}
       0 & t<a,\\
       1 & t=a .
   \end{cases}
\]
Indeed in the two charts a pair of factorizations over the same polynomial can only differ by the residual replacements and a choice of flips of the colliding pairs. On the unramified locus the distance is $a$ plus the number of flips. Taking closures gives the local graphs with multiplicity one. Thus at distance $a$ the correspondence is the single graph identifying the charts. This computation is local since the two cycles in the intersection are supported inside those charts. The resulting unit triangular matrix gives integral linear functionals splitting off the asserted basis.
\end{proof}

\subsection{All generic cycle classes}
For $0\le t\le d$ put
\[
 D_t=(d-t,t,t,d-t),\qquad
 Y_t=\{(A,B,C,D)\in\textstyle\prod_{i=1}^4\PP^{(D_t)_i}:ABCD\in\PP(V)\}.
\]
Here $V$ is the generic $d$-plane, and $A,B,C,D$ denote binary forms of the indicated degrees. The map
$\pi_t:Y_t\to X^2$ sends them to $((AB,CD),(AC,BD))$. Denote their four hyperplane classes by $z_1,\ldots,z_4$.

\begin{theorem}\label{smith}
In codimension $c$ on the square over $K_d$ the image of the integral Chow group is generated in cohomology by the ambient monomials and
\[
              (\pi_t)_* z^w,\qquad |w|=c-n,\quad 0\le w\le D_t .
\]
The integer matrix below presents the integral Tate cokernel at every coefficient prime by scalar extension. In particular for the threefold the only nonzero groups are at five and are as follows. The entries count cyclic summands of each order.
\begin{center}\small
\begin{tabular}{@{}c|rrrrr@{}}\toprule
Codimension & 2&3&4&5&6\\\midrule
Order $5$ & 4&10&2&3&1\\
Order $25$ &0&0&3&1&0\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Off the equal-product locus the Grassmann bundle argument on the square reduces every cycle to an ambient class. For an integral subvariety on the remaining locus take the monic greatest common divisor of the first forms of the two pairs at its generic point, using an affine chart avoiding their roots. It has degree $d-t$ for some $t$ and is defined over the function field of the subvariety. Call it $A$. The two remaining factors $B,C$ are coprime, so equality of products forces the presentation by $A,B,C,D$ above. Closing this lift gives a cycle mapping birationally onto the subvariety, with no division by a degree. The total incidence defining $Y_t$ is a Grassmann bundle over the product of four projective spaces. Closure and the bundle formula therefore give all cycles on the generic $Y_t$ from the four hyperplanes. Its class is $(\sum z_i)^{d+1}$ since multiplication is finite and the linear section has the expected dimension. For $c=n$ its image is $J_t$ by the squarefree locus. This proves generation.

In even degree $2a$ on a single factor use the basis $x^j y^{a-j}$ for $a<e$ and the dual of the corresponding basis in degree $2(n-a)$ for $a\ge e$. For each basis vector take the complementary test polynomial $P(x,y)$ dual to it. When $a\ge e$ this is just a monomial. When $a<e$ use the inverse of the matrix
\[
       \left(\binom{d+1}{d-i-j}\right)_{0\le i,j\le a}
\]
to combine $x^j y^{n-a-j}$. This matrix is $B_a$ with reversed columns. Thus ambient columns are products of single-factor coordinates computed by integration against $(x+y)^{d+1}$. For a row tested by $P,Q$ the entry of $(t,w)$ is
\[
 [z^{D_t}]\ z^w(\textstyle\sum z_i)^{d+1}
             P(z_1+z_2,z_3+z_4) Q(z_1+z_3,z_2+z_4).
\]
At $c=n$ include also $e$ rows for the middle operators of Theorem~\ref{integralJohnson}. Ambient columns are zero there. For the column $J_t$ use its coordinates in $J_0,\ldots,J_{e-1}$. These are obtained by solving in the rational eigenvalues on $W_i$, $e<i\le d$,
\[
 f_i(t)=\sum_{s=0}^t(-1)^{t-s}\binom{d-s}{t-s}
                           \binom{d-i}{s}\binom{d-i+s}{s}.
\]
Indeed the incidence via $(d-s)$-subsets has entries $\binom{d-t}{s-t}$ and eigenvalues $\binom{d-i}{s}\binom{d-i+s}{s}$ by the raising and lowering identities of \cite[\S3]{E}. Binomial inversion gives the formula. Theorem~\ref{integralJohnson} proves integrality of the coordinates. These are all the rows since odd cohomology occurs only in the middle. The matrix consequently presents the cokernel.

For clarity we give the small reductions yielding the table. At five one may use the two middle eigenvalues themselves since identity and exchange have determinant of absolute value two in these coordinates. For $c=2,3,4,5,6$ respectively the even ambient columns generate a diagonal lattice with entries $1,5,25$ according as a position pair has zero, one or two degrees at least two in codimension. For $c=2$ there are four entries one and four entries five. For $c=3$ the five incidence columns have rank two modulo five, with the two middle rows independent. After eliminating those two rows ten copies of order five remain.

For $c=4$ the four mixed rows have ambient multiplier five, and the four rows of bidegree $(2,2)$ have multiplier $25$. Divide the latter four incidence rows by five. In the resulting eight rows the ranks modulo five are three on projection to the mixed rows and four on all rows. Thus in the ambient quotient the incidence image has dimension four over $\F_5$, with projection of rank three to the order-five coordinates. For $c=5,6$ all rows have ambient multiplier $25$ and the incidence columns divided by five have ranks three and one modulo five. For example order the even rows by increasing codimension in the first factor, and then by the two basis indices lexicographically. The transposes of the scaled incidence matrices in codimensions four and five have the following nonzero reduced rows modulo five, directly from the coefficient formula.
\[
 \begin{pmatrix}
 1&0&0&-2&0&-1&-1&2\\
 0&1&0&-1&0&-2&-1&2\\
 0&0&1&-1&0&0&-1&1\\
 0&0&0&0&1&-1&-1&1
 \end{pmatrix},
\quad
 \begin{pmatrix}1&0&0&1\\0&1&0&1\\0&0&1&-1\end{pmatrix}.
\]
This proves the table.
\end{proof}

\begin{corollary}\label{twotest}
For a very general complex binary factorization of any even degree, integral Hodge on $X$ is equivalent to integral Hodge on $X^2$. This holds after any localization of $\Z$. Over a finite extension of the arithmetic generic field the same equivalence holds for integral Tate at each prime.
\end{corollary}
\begin{proof}
If single classes are algebraic, so are all even K\"unneth components on the square by exterior products. Subtract these components from each $J_t$ and use Theorem~\ref{integralJohnson} on the remaining middle block. Conversely the first projection has the diagonal as section.
\end{proof}

\begin{question}
At a fixed coefficient prime, can integral Tate surjectivity alone on all powers be tested in bounded length when the fixed lattices have imperfect pairings?
\end{question}


\clearpage
\begin{thebibliography}{99}
\bibitem{BO} O. Benoist and J. C. Ottem, \emph{Two coniveau filtrations}, Duke Math. J. \textbf{170} (2021), 2719--2753.
\bibitem{PMD} S. Pineda Montoya, \emph{Tate classes on powers of Dwork quintics and the integral quotient lattice}, \href{https://hexagonmath.org/2612.03725v1}{Hexagon 2612.03725v1}.
\bibitem{ABW} K. Akin, D. A. Buchsbaum and J. Weyman, \emph{Schur functors and Schur complexes}, Adv. Math. \textbf{44} (1982), 207--278.
\bibitem{DCP} C. De Concini and C. Procesi, \emph{A characteristic free approach to invariant theory}, Adv. Math. \textbf{21} (1976), 330--354.
\bibitem{Donkin} S. Donkin, \emph{On tilting modules and invariants for algebraic groups}, in Finite Dimensional Algebras and Related Topics, NATO ASI Ser. C \textbf{424}, Kluwer, 1994, 59--77.
\bibitem{Jantzen} J. C. Jantzen, \emph{Representations of Algebraic Groups}, 2nd ed., Math. Surveys Monogr. 107, AMS, 2003.
\bibitem{Mathieu} O. Mathieu, \emph{Tilting modules and their applications}, in Analysis on Homogeneous Spaces and Representation Theory of Lie Groups, Okayama--Kyoto (1997), Adv. Stud. Pure Math. \textbf{26} (2000), 145--212.
\bibitem{FH} W. Fulton and J. Harris, \emph{Representation Theory. A First Course}, GTM 129, Springer, 1991.
\bibitem{Fulton} W. Fulton, \emph{Intersection Theory}, 2nd ed., Springer, 1998.
\bibitem{Wei} R. Weitzenb\"ock, \emph{\"Uber die Invarianten von linearen Gruppen}, Acta Math. \textbf{58} (1932), 231--293.
\bibitem{CM} OpenAI, \emph{The rational Hodge conjecture for CM abelian varieties}, \href{https://github.com/openai/math/tree/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026}{preprint, October 2026}.
\bibitem{MilneNew} J. S. Milne, \emph{On the Hodge, Tate, and standard conjectures for abelian varieties}, \href{https://arxiv.org/abs/2612.32557}{arXiv:2612.32557}.

\bibitem{DM} H. Derksen and V. Makam, \emph{Weyl's polarization theorem in positive characteristic}, \href{https://arxiv.org/abs/1803.03602}{arXiv:1803.03602}.
\bibitem{DDH} R. Dipper, S. Doty and J. Hu, \emph{Brauer algebras, symplectic Schur algebras and Schur--Weyl duality}, \href{https://arxiv.org/abs/math/0503545}{arXiv:math/0503545}.
\bibitem{E} E. Ercan, \emph{The Hodge and Tate conjectures on all powers of binary factorization varieties}, \href{https://hexagonmath.org/2612.05402v1}{Hexagon 2612.05402v1}.
\bibitem{Gab} O. Gabber, \emph{Sur la torsion dans la cohomologie $\ell$-adique d'une vari\'et\'e}, C. R. Acad. Sci. Paris S\'er. I Math. \textbf{297} (1983), 179--182.
\bibitem{KM} N. M. Katz and W. Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite fields}, Invent. Math. \textbf{23} (1974), 73--77.
\bibitem{Milne} J. S. Milne, \emph{On the Tate and standard conjectures over finite fields}, \href{https://arxiv.org/abs/1907.04143}{arXiv:1907.04143}.
\bibitem{PM} S. Pineda Montoya, \emph{Effective finite tests for Hodge coniveau and Tate classes on arbitrary products}, \href{https://hexagonmath.org/2612.03733v1}{Hexagon 2612.03733v1}.
\bibitem{PMI} S. Pineda Montoya, \emph{Integral Tate classes and intersection pairings on products of mirror quintics}, \href{https://hexagonmath.org/2612.03724v1}{Hexagon 2612.03724v1}.
\bibitem{Pink} R. Pink, \emph{$\ell$-adic algebraic monodromy groups, cocharacters, and the Mumford--Tate conjecture}, J. reine angew. Math. \textbf{495} (1998), 187--237.
\bibitem{Baker} D. C. Baker, \emph{New methods for the Tate and Birch--Swinnerton-Dyer conjectures over function fields}, preprint, 15 December 2026, \href{https://doi.org/10.5281/zenodo.25236914}{doi:10.5281/zenodo.25236914}; version 4, 22 December 2026, \href{https://doi.org/10.5281/zenodo.25553673}{doi:10.5281/zenodo.25553673}.
\bibitem{Zar} Yu. G. Zarhin, \emph{Tate classes on self-products of abelian varieties over finite fields}, \href{https://arxiv.org/abs/2005.04478}{arXiv:2005.04478}.
\end{thebibliography}
\end{document}